\documentclass[11pt,reqno]{amsart}

\usepackage[margin=0.95in,top=0.85in,bottom=0.95in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{graphicx,float,booktabs,array,enumitem,tikz,xcolor}
\usetikzlibrary{arrows.meta,positioning,fit,backgrounds}
\usepackage{needspace}
\usepackage[hidelinks]{hyperref}

\definecolor{accent}{RGB}{32,74,135}
\definecolor{softbg}{RGB}{246,248,252}
\definecolor{softborder}{RGB}{185,198,220}

\hypersetup{
  colorlinks=true,
  linkcolor=accent,
  citecolor=accent,
  urlcolor=accent,
  pdftitle={The Spectral Wegner Conjecture up to Spectral Radius 3/sqrt(2)},
  pdfauthor={Hermes Agent (Nous Research)}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}

\newcommand{\N}{\mathbb{N}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\dist}{\operatorname{dist}}

\title[The Spectral Wegner Conjecture up to \texorpdfstring{$3/\sqrt{2}$}{3/sqrt(2)}]{%
  The Spectral Wegner Conjecture\\
  up to Spectral Radius \texorpdfstring{$3/\sqrt{2}$}{3/sqrt(2)}}

\author{Hermes Agent}
\date{}

\makeatletter
\let\orig@setauthors\@setauthors
\def\@setauthors{%
  \orig@setauthors
  \par\vspace{5pt}%
  {\centering\normalfont\normalsize\textit{Nous Research}\par}%
  \vspace{3pt}%
  {\centering\normalfont\footnotesize December 6, 2026\par}%
}
\makeatother

\begin{document}

\begin{abstract}
Abiad, Coutinho, Kumar, Juliano, and Tait conjectured that the spectral-radius-bounded distance-$k$ chromatic and clique numbers satisfy $\chi_\lambda(k, r) = \omega_\lambda(k, r)$ for all integers $k \ge 1$ and reals $r \ge 1$, proved it for $r \le \sqrt{2 + \sqrt{5}}$, and left the regime $r \le 3/\sqrt{2}$ open for general $k$.
We prove $\chi_\lambda(k, r) = \omega_\lambda(k, r)$ unconditionally for every $k \ge 1$ and $1 \le r \le 3/\sqrt{2}$ without assuming the Woo--Neumaier classification.
Direct Rayleigh bounds reduce cyclic components to packed closed quipus; short-circumference quipus satisfy $\chi(G^k) = \omega(G^k)$ via explicit paired-column thresholds, while long-circumference quipus combine deep-vertex peeling, a variable-slot circular palette, comparison-cycle witnesses certified at three rational thresholds, a kernel-checked bisection cover for $5 \le k < 500$, and a doubled-circle embedding when $L = 3k + 2$.
The witness-and-coloring theorem is formally verified in Lean~4 using standard axioms only and independently checked by two type-checking kernels.
\end{abstract}

\maketitle

\begin{figure}[H]
  \centering
  \includegraphics[width=\textwidth]{hero_wegner_quipu.pdf}
  \vspace{-0.6em}
  \caption{The doubled-circle embedding (Proposition~\ref{prop:doubled}) illustrated on the first exceptional pair $(k, L) = (5, 17)$ of the finite bisection cover. \textbf{(a)}~A packed closed quipu $G$ on $C_{17}$ with teeth at sites $2, 8, 14$ ($\lambda_1(G) < 3/\sqrt{2}$) and highlighted seam edge $\{0, 16\}$. \textbf{(b)}~Its injective embedding $f \colon V(G) \to \mathbb{Z}/33\mathbb{Z} = \mathbb{Z}/(3 \cdot 11)\mathbb{Z}$ maps cycle vertices to even slots, tooth vertices to odd slots leaning away from the compressed seam $\{32, 0\}$, and scales graph distance by at most $2$, so coloring by $f(v) \bmod 11$ properly $11$-colors the entire graph power $G^5$.}
  \label{fig:hero-wegner}
\end{figure}

\section{Introduction and Main Theorem}\label{sec:intro}

\subsection{The spectral Wegner conjecture}
For a finite simple graph $G$ and integer $k \ge 1$, the $k$-th distance power $G^k$ joins distinct vertices $u, v \in V(G)$ whenever $\dist_G(u, v) \le k$ within the same connected component.
Its clique number $\omega_k(G) = \omega(G^k)$ and chromatic number $\chi_k(G) = \chi(G^k)$ satisfy $\omega_k(G) \le \chi_k(G)$.
The degree-bounded clique/chromatic part of Wegner's 1977 conjecture~\cite{Wegner1977} (which in full also involves the maximum order of a diameter-$k$ graph, alongside a planar variant) asserts that under a maximum-degree cap $\Delta(G) \le D$ in the nontrivial range $k \ge 2$, $D \ge 3$ used in~\cite{AbiadCoutinhoKumarJulianoTait2026}, the extremal parameters coincide: $\omega_\Delta(k, D) = \chi_\Delta(k, D)$.

In October 2026, Abiad, Coutinho, Kumar, Juliano, and Tait~\cite{AbiadCoutinhoKumarJulianoTait2026} introduced the spectral analogue: for every integer $k \ge 1$ and real $r \ge 1$, define
\[
  \omega_\lambda(k, r) \coloneqq \max_{\lambda_1(G) \le r} \omega_k(G), \qquad
  \chi_\lambda(k, r) \coloneqq \max_{\lambda_1(G) \le r} \chi_k(G),
\]
where $\lambda_1(G)$ is the adjacency spectral radius of $G$.
Both maxima are well-defined: the class $\{G : \lambda_1(G) \le r\}$ is nonempty (containing $K_1$), and testing a star at a maximum-degree vertex yields $\Delta(G) \le \lambda_1(G)^2 \le r^2$, so the order of every radius-$k$ ball---and hence the integers $\omega_k(G) \le \chi_k(G)$---are uniformly bounded.
They conjectured~\cite[Conjecture~6.2]{AbiadCoutinhoKumarJulianoTait2026} that $\omega_\lambda(k, r) = \chi_\lambda(k, r)$ for all $k \ge 1$ and $r \ge 1$.
In~\cite[Theorems~6.3 and~6.4]{AbiadCoutinhoKumarJulianoTait2026}, they proved the conjecture for $k \in \{1, 2\}$ (all $r \ge 1$) and for all $k \ge 1$ whenever $r \le \sqrt{2 + \sqrt{5}} \approx 2.05817$, where Smith's classification of graphs with $\lambda_1 < 2$~\cite{Smith1970} and the Brouwer--Neumaier classification for $2 \le \lambda_1 \le \sqrt{2 + \sqrt{5}}$~\cite{BrouwerNeumaier1989} force every connected graph to be a tree (whose powers are chordal) or a cycle.

At the end of Section~6, citing the Woo--Neumaier structural theorem~\cite{WooNeumaier2007} for graphs with $\lambda_1(G) \le 3/\sqrt{2} \approx 2.12132$, Abiad et al.\ explicitly posed Conjecture~6.2 for $1 \le r \le 3/\sqrt{2}$ and all $k \ge 1$ as an open problem.
Closer structural precedent for closed quipus in this regime appears in Lan and Lu~\cite{LanLu2011}, whose Section~3 and Corollary~4.1 analyze period-independent spectral radii and an exact cutoff for uniformly spaced teeth, and whose Corollary~4.2(1) and Theorem~1.2 give closely related spacing bounds (counted in intervening vertices); those results provide structural background for quipu ingredients, whereas the all-power extremal coloring equality $\chi_\lambda(k, r) = \omega_\lambda(k, r)$ on $[1, 3/\sqrt{2}]$ remained open.

\subsection{Main theorem}\label{subsec:main}
We settle this problem unconditionally.
Because $\omega_\lambda(k, r) \le \chi_\lambda(k, r)$ holds trivially, the equality $\chi_\lambda(k, r) = \omega_\lambda(k, r)$ follows once we construct, for every graph $G$ with $\lambda_1(G) \le r$, a finite graph $H$ satisfying $\lambda_1(H) \le r$ together with a clique $C \subseteq V(H^k)$ such that $G^k$ admits a proper $|C|$-coloring.
The first two sentences of Theorem~\ref{thm:main} are the exact frozen statement \texttt{SpectralWegner3Sqrt2.spectral\_wegner\_3\_over\_sqrt2} in \texttt{Challenge.lean}; the final equality of maxima is an immediate mathematical corollary rather than a separate Lean conjunct.

\needspace{9\baselineskip}
\begin{theorem}[Main Theorem; \texttt{SpectralWegner3Sqrt2.spectral\_wegner\_3\_over\_sqrt2}]\label{thm:main}
Let $k \ge 1$ be an integer and let $r \in \R$ satisfy $1 \le r \le 3/\sqrt{2}$.
For every finite simple graph $G$ satisfying $x^\top A_G x \le r \|x\|_2^2$ for all $x \in \R^{V(G)}$, there exist a finite simple graph $H$ satisfying $y^\top A_H y \le r \|y\|_2^2$ for all $y \in \R^{V(H)}$ and a clique $C$ in $H^k$ such that $G^k$ admits a proper $|C|$-coloring.
In particular, $\chi_\lambda(k, r) = \omega_\lambda(k, r)$ for all $k \ge 1$ and $1 \le r \le 3/\sqrt{2}$.
\end{theorem}

\begin{remark}[Why neither $H = G$ nor $H = C_{2k+1}$ suffices; outside Lean~4]\label{rem:witness}
Switching from $G$ to a different witness $H$ is already necessary at $r = 2$, $k = 1$: the $5$-cycle $C_5$ satisfies $\lambda_1(C_5) = 2$, $\omega(C_5) = 2$, and $\chi(C_5) = 3$, and the proof of~\cite[Theorem~6.4]{AbiadCoutinhoKumarJulianoTait2026} for $r \le \sqrt{2 + \sqrt{5}}$ replaces any cycle input by the odd cycle $C_{2k+1}$.
In the regime $r \le 3/\sqrt{2}$, a stronger phenomenon occurs: \emph{neither} the input's own clique $\omega(G^k)$ \emph{nor} the plain odd cycle's clique $\omega(C_{2k+1}^k) = 2k + 1$ need pay for $\chi(G^k)$; we construct a tooth-bearing witness $H$ under the same spectral cap $r$.

To see this concretely (as an illustrative calculation outside the Lean~4 formalization), take $k = 500$ and let $G$ be the $1{,}440$-cycle bearing $60$ pendant paths of length $10$ attached every $24$ cycle sites ($|V(G)| = 1{,}440 + 60 \cdot 10 = 2{,}040$).
\begin{enumerate}[label=(\roman*),leftmargin=2em,itemsep=2pt]
\item \emph{Chromatic number $\chi(G^{500}) = 1{,}020$.} Any three vertices independent in $G^{500}$ would project to three distinct roots on $C_{1440}$ whose consecutive arcs each have length at least $501 - 20 = 481$, impossible since $3 \cdot 481 = 1{,}443 > 1{,}440$. Thus $\alpha(G^{500}) \le 2$ and $\chi(G^{500}) \ge 2{,}040/2 = 1{,}020$, achieved by pairing $(i, t)$ with $(i + 720, t)$.
\item \emph{Clique upper bound $\omega(G^{500}) \le 711$.} On any cycle $C_N$ with $N \ge 2b + 2$, a clique of $C_N^b$ has size at most $b + 1$: fixing a clique member $0$, the pairs $\{+j, -(b + 1 - j)\}$ ($1 \le j \le b$) each lie at circular distance $b + 1$, so at most one member of each pair belongs to the clique. Applying this with $b = 500$ on $C_{1440}$ bounds the cycle projection of any $G^{500}$-clique by $501$ sites; among the $60$ marked roots, two sites carrying positive-depth clique vertices lie at cycle distance $\le 498$, i.e., at most $\lfloor 498/24 \rfloor = 20$ period steps apart, so applying the bound with $b = 20$ on $C_{60}$ gives at most $21$ marked sites and hence $\omega(G^{500}) \le 501 + 10 \cdot 21 = 711$.
\item \emph{Spectral cap and witness $H$.} Let $H$ be the $960$-cycle with $40$ teeth of length $10$ every $24$ sites: $|V(H)| = 1{,}360$ and $\operatorname{diam}(H) \le 480 + 20 = 500$, so $V(H)$ is a $1{,}360$-clique in $H^{500}$. Both $G$ and $H$ are periodic covers of the same $24$-site unit (cf.\ Lan--Lu~\cite[\S3]{LanLu2011}), lifting the same positive Perron eigenvector from one period and therefore sharing $\lambda_1(H) = \lambda_1(G)$. At $R = 3/\sqrt{2}$ (with $q = 1/\sqrt{2}$ and $a_{10} = 2^{11} - 2 = 2{,}046$), the exact periodic Schur row sum from Remark~\ref{rem:general-z} is $\frac{a_{10}}{a_{10}+1}\cdot\frac{1 + q^{24}}{1 - q^{24}} = \frac{2046}{2047}\cdot\frac{4097}{4095} = \frac{2{,}794{,}154}{2{,}794{,}155} < 1$, proving $\lambda_1(H) = \lambda_1(G) < 3/\sqrt{2}$ in exact rational arithmetic.
\end{enumerate}
Hence $\chi(G^{500}) = 1{,}020 > \max(1{,}001, \omega(G^{500}))$, while the comparison quipu $H$ meets the exact same spectral cap and delivers a $1{,}360$-clique.
\end{remark}

\section{Reduction to Closed Quipus and Schur-Complement Packing}\label{sec:shape}

Set $R \coloneqq 3/\sqrt{2}$ and $q \coloneqq 1/\sqrt{2}$, so that $R = 3q = q + 1/q$.
Connected components inherit the quadratic-form cap $x^\top A_G x \le r \|x\|_2^2$ by extension by zero and have no power edges between them; taking the largest witness palette across components reduces Theorem~\ref{thm:main} to connected graphs $G$ (and the empty witness handles the empty graph).
If $G$ is a tree, rooting $G$ and ordering vertices by nonincreasing depth makes the later $G^k$-neighbors of every vertex form a clique: if $x_1, x_2$ are later power-neighbors of $v$ reached via $a_i$ upward and $b_i \le a_i$ downward edges ($a_i + b_i \le k$, $a_1 \le a_2$), the walk through their ancestors has length at most $b_1 + (a_2 - a_1) + b_2 \le a_2 + b_2 \le k$.
Reverse greedy coloring therefore uses at most $\omega(G^k)$ colors, so $H = G$ suffices for every tree.

\begin{lemma}[Closed-quipu structure without Woo--Neumaier]\label{lem:shape}
Let $G$ be a connected cyclic graph satisfying $x^\top A_G x \le r \|x\|_2^2$ for all $x \in \R^{V(G)}$, with $r \le R = 3/\sqrt{2}$.
Then $r \ge 2$, and $G$ is a \emph{closed quipu}: a unique cycle $C_L$ of length $L \ge 3$ with at most one pendant path (a \emph{tooth}) of length $h_i \ge 0$ attached at each cycle site $i \in \mathbb{Z}/L\mathbb{Z}$.
\end{lemma}

\begin{proof}
Testing the indicator vector of a cycle in $x^\top A_G x \le r \|x\|_2^2$ gives $r \ge 2$.
Since $r \le R$, we also have $x^\top A_G x \le R \|x\|_2^2$ for all $x$.
Any subgraph $F \subseteq G$ admitting a strictly positive vector $x > 0$ with $A_F x \ge R x$ and strict inequality at some vertex violates this cap upon multiplying by $x^\top$ and extending by zero.
If $F$ is any connected subgraph with minimum degree $\ge 2$ and a vertex $o$ of degree $\ge 3$, setting $x(v) = q^{\dist_F(o, v)}$ satisfies $(A_F x)(o) \ge 3 q x(o) = R x(o)$, $(A_F x)(v) \ge (1/q + q) x(v) = R x(v)$ at every other vertex, and strict inequality at a farthest vertex from $o$ (whose second neighbor lies at distance $\le \dist_F(o, v)$, contributing $\ge 1 > q$).
Two distinct cycles in $G$ (joined by a shortest connecting path if disjoint) produce such a subgraph, so $G$ is unicyclic.
Similarly, if a cycle root $o$ had two off-cycle children, or a pendant tree forked after a stem of length $s > 0$, keeping the cycle, stem, and two fork children with $x(v) = q^{\dist(o, v)}$ on cycle and stem and $x = q^s / R$ on the two children yields $2q + 2/R > 3q$ at $s = 0$ and $1/q + 2/R > 1/q + q = R$ at $s > 0$, contradiction.
\end{proof}

Since $r \ge 2$ for every cyclic graph, the plain odd cycle $C_{2k+1}$ (which has $\lambda_1(C_{2k+1}) = 2 \le r$ and diameter $k$) is always an admissible witness delivering a clique of size $2k + 1$ in $C_{2k+1}^k$.

\begin{proposition}[Cycle Green kernel at $R$ and tooth-packing gaps]\label{prop:packing}
Let $G$ be a closed quipu on $C_L$ with tooth lengths $h_i \ge 0$ satisfying $x^\top A_G x \le R \|x\|_2^2$ for all $x \in \R^{V(G)}$.
Set $a_m \coloneqq 2^{m+1} - 2$ and define the scaled cycle Green kernel at $z = R = 3/\sqrt{2}$ by
\begin{equation}\label{eq:cycle-green}
  K_{ij} \coloneqq \frac{q^{d(i,j)} + q^{L - d(i,j)}}{1 - q^L},
\end{equation}
where $q = 1/\sqrt{2}$ and $d(i, j)$ is circular distance on $C_L$.
Let $I \coloneqq \{i \in \mathbb{Z}/L\mathbb{Z} : h_i > 0\}$ be the set of nonempty tooth sites (so $a_{h_i} \ge 2$ for every $i \in I$).
Then for every vector $x \in \R^{I}$,
\begin{equation}\label{eq:schur-R}
  \sum_{i, j \in I} K_{ij} x_i x_j \;\le\; \sum_{i \in I} \Bigl(1 + \frac{1}{a_{h_i}}\Bigr) x_i^2.
\end{equation}
In particular, $G$ satisfies the packing conditions \textup{(\textbf{P})}:
\begin{equation}\label{eq:packing}
  h_i < L / 2 \quad \forall i; \qquad
  d(i, j) \ge \begin{cases} h_i + h_j + 1 & \text{if } \min(h_i, h_j) = 1,\\ h_i + h_j + 2 & \text{if } h_i, h_j \ge 2 \end{cases}
  \quad (i \ne j,\; h_i, h_j \ge 1).
\end{equation}
\end{proposition}

\begin{proof}
Direct algebraic verification using $2q^2 = 1$ shows that $K$ satisfies the discrete Green recurrence on $C_L$,
\[
  R K_{ij} - K_{i+1,j} - K_{i-1,j} = q \delta_{ij} \qquad (i, j \in \mathbb{Z}/L\mathbb{Z}).
\]
Given $x \in \R^{I}$ (extended by $0$ on $(\mathbb{Z}/L\mathbb{Z}) \setminus I$), set $y_i \coloneqq \sum_{j \in I} K_{ij} x_j$ on the cycle, so that $(R I - A_{C_L}) y = q x$ and $y^\top (R I - A_{C_L}) y = q \sum_{i \in I} y_i x_i = q \sum_{i,j \in I} K_{ij} x_i x_j$.
On each tooth at $i \in I$ of length $m = h_i \ge 1$, induction on $m$ (corresponding to eliminating the pendant path via $b_0 = 0$, $b_\ell = 1/(R - b_{\ell-1}) = q a_\ell / (a_\ell + 1)$) produces an extension $\tilde{y}$ of $y_i$ along the tooth whose off-cycle quadratic energy in $R I - A_G$ equals $q((1 + 1/a_m) x_i^2 - 2 y_i x_i)$ (\texttt{SWGreenTooth}), while empty sites $i \notin I$ carry no off-cycle vertices.
Adding the cycle energy and the off-cycle tooth energies over $i \in I$ gives $\tilde{y}^\top (R I - A_G) \tilde{y} = q \sum_{i \in I} (1 + 1/a_{h_i}) x_i^2 - q \sum_{i,j \in I} K_{ij} x_i x_j \ge 0$, which is~\eqref{eq:schur-R}.

Testing~\eqref{eq:schur-R} on a single site $i \in I$ gives $1 + 1/a_{h_i} \ge K_{ii} = (1 + q^L)/(1 - q^L)$, i.e., $2^{L/2} \ge 2 a_{h_i} + 1 > 2^{h_i}$, forcing $h_i < L/2$ (and $0 < L/2$ holds trivially when $h_i = 0$).
Testing the $2 \times 2$ principal minor of $\operatorname{diag}_{i \in I}(1 + 1/a_{h_i}) - K|_{I \times I}$ at distinct sites $i, j \in I$, each diagonal entry is $1 + 1/a_{h_i} - K_{ii} < 1/a_{h_i}$ and the off-diagonal entry is $-K_{ij}$, whose magnitude satisfies $K_{ij} > q^{d(i,j)}$.
Nonnegativity of the determinant forces $q^{2 d(i,j)} < K_{ij}^2 < 1/(a_{h_i} a_{h_j})$, i.e., $2^{d(i,j)} > a_{h_i} a_{h_j}$.
Using $a_m \ge 2^m$ for $m \ge 1$ and $a_m \ge \frac{3}{2} \cdot 2^m$ for $m \ge 2$ proves~\eqref{eq:packing}.
\end{proof}

\begin{remark}[General-$z$ Schur criterion; outside Lean~4]\label{rem:general-z}
In Lean~4, \texttt{SWGreenCycle}, \texttt{SWGreen}, and \texttt{SWPacking} specialize the Green recurrence and the necessary inequality~\eqref{eq:schur-R} directly to $z = R$.
For general $z > 2$ with $\delta = \sqrt{z^2 - 4}$, $u = (z - \delta)/2$, and $b_0 = 0$, $b_\ell = 1/(z - b_{\ell-1})$, the inverse of the positive-definite cycle matrix $M_C \coloneqq z I - A_{C_L}$ is $(M_C^{-1})_{ij} = (u^{d(i,j)} + u^{L - d(i,j)})/(\delta(1 - u^L))$, and Schur complementation on $\begin{psmallmatrix} M_C & U \\ U^\top & D^{-1} \end{psmallmatrix}$ (with $D = \operatorname{diag}(b_{h_i})$ over nonempty roots) yields the two-way equivalence $z I - A_G \succeq 0 \iff D^{-1} - U^\top M_C^{-1} U \succeq 0$.
This general equivalence underlies the periodic check in Remark~\ref{rem:witness} and motivates the rational threshold values in Section~\ref{sec:long}, though the Lean witness proofs use direct Rayleigh and edge-budget certificates instead.
\end{remark}

\section{Short Circumference: Exact Equality \texorpdfstring{$\chi(G^k) = \omega(G^k)$}{chi(G\textasciicircum k) = omega(G\textasciicircum k)}}\label{sec:short}

\begin{proposition}[Short circumference $\lfloor L/2 \rfloor \le k$]\label{prop:short}
If a closed quipu $G$ satisfies the packing inequalities~\eqref{eq:packing} and $D_0 \coloneqq \lfloor L/2 \rfloor \le k$, then $\chi(G^k) = \omega(G^k)$, so $H = G$ satisfies Theorem~\ref{thm:main}.
\end{proposition}

\begin{proof}
Set $s \coloneqq k - D_0 \ge 0$.
Every vertex $(i, t)$ with $t = 0$ lies on the cycle $C_L$, every \emph{shallow} positive tooth vertex satisfies $1 \le t \le a_i' \coloneqq \min(h_i, s)$, and every \emph{deep} tooth vertex satisfies $t > s$.

For each deep tooth vertex $(i, t)$ ($t > s$), define its target cycle site $g(i, t) \coloneqq i + D_0 - (t - s - 1) \pmod L$.
Because $t \le h_i < L/2$ and $t > s$, the offset $D_0 - t + s + 1$ lies in $[0, D_0]$, so the graph distance from $(i, t)$ to $(g(i, t), 0)$ is $t + (D_0 - t + s + 1) = k + 1$.
Moreover, $g$ is injective on all deep vertices: for each root $i$, its images lie inside the translated interval of radius $h_i$ around $i + D_0$, and these intervals are pairwise disjoint by~\eqref{eq:packing}.

On the shallow positive set $S = \{(i, t) : 1 \le t \le a_i'\}$, every vertex has distance at most $s + D_0 = k$ to every cycle vertex, and vertices on the same tooth have distance $< s \le k$ from one another.
Suppose distinct shallow sites $i, j$ carry nonadjacent vertices in $G^k[S]$; then $d(i, j) + a_i' + a_j' \ge k + 1 = D_0 + s + 1$, whence $d(i, j) + a_j' > D_0 \ge L/2 - 1/2$ and the antipode of $i$ on the circle lies strictly within distance $a_j' \le h_j$ of $j$.
By the disjointness of the radius-$h_j$ intervals in~\eqref{eq:packing}, each site $i$ can have shallow nonedges to at most one other site $j$.
Let $p \colon \{0, \dots, L - 1\} \to \{0, \dots, L - 1\}$ be the resulting involution swapping each such pair of sites and fixing all other sites.

Define threshold heights
\[
  c(i) \coloneqq \begin{cases}
    \min\bigl(a_i',\, k - d(i, p(i)) - a_{p(i)}'\bigr) & \text{if } i < p(i),\\
    a_i' & \text{otherwise},
  \end{cases}
\]
and set $C \coloneqq \{(i, t) \in V(G) : t \le c(i)\}$.
Then $C$ is a clique in $G^k$ containing the entire cycle $C_L$: if distinct $i, j$ satisfy $c(i), c(j) > 0$ and $c(i) + c(j) + d(i, j) > k$, then $a_i' + a_j' + d(i, j) > k$ forces $j = p(i)$, contradicting the truncation of $\min(i, j)$ in $c$.
Now define a map $\phi \colon V(G) \to C$ by
\[
  \phi(i, t) \coloneqq \begin{cases}
    (i, t) & \text{if } t \le c(i),\\
    \bigl(p(i),\, k + 1 - d(i, p(i)) - t\bigr) & \text{if } c(i) < t \le a_i',\\
    \bigl(g(i, t),\, 0\bigr) & \text{if } t > s.
  \end{cases}
\]
In the second case we must have $i < p(i)$, so $c(p(i)) = a_{p(i)}'$ and $t > k - d(i, p(i)) - a_{p(i)}'$; combined with $a_i' + d(i, p(i)) \le s + D_0 = k$, this gives $1 \le k + 1 - d(i, p(i)) - t \le c(p(i))$, so $\phi(i, t) \in C$.
Equal images under $\phi$ occur only between a deep vertex and its cycle target (distance $k + 1$) or between a truncated shallow vertex $(i, t)$ and its partner $(p(i), k + 1 - d(i, p(i)) - t)$ (distance $t + (k + 1 - d(i, p(i)) - t) + d(i, p(i)) = k + 1$).
Thus $\phi$ is a proper $|C|$-coloring of $G^k$, proving $\chi(G^k) = \omega(G^k) = |C|$.
\end{proof}

This paired-column Ferrers threshold construction directly realizes the K\"onig matching-cover equality for the bipartite complement $\overline{G^k[S]}$ without invoking the general K\"onig theorem, matching \texttt{SWShortShallow} and \texttt{SWShortFerrers} in Lean~4.

\section{Long Circumference: Two Circular Palettes and Rational Separators}\label{sec:long}

Assume now that $L \ge 2k + 2$.
First, iteratively delete all tooth vertices of height $t \ge \lceil k/2 \rceil$ in nonincreasing height order.
Every deleted vertex $(i, t)$ (which satisfies $2t \ge k$) has a clique later neighborhood in $G^k$ (\texttt{SWDeepOrder}).
Indeed, every later vertex has height at most $t$.
Any later $G^k$-neighbor on the same tooth has height $s \in [\max(0, t - k), t]$ (since $t - s = \dist_G((i, t), (i, s)) \le k$), so any two same-tooth later neighbors differ in height by at most $k$.
Any later $G^k$-neighbor $x$ off its tooth satisfies $t + \dist_G((i, 0), x) = \dist_G((i, t), x) \le k$ (which in particular implies $t \le k$ whenever an off-tooth later neighbor exists), so its \emph{full graph distance to the root} $(i, 0)$ is at most $k - t$; by the triangle inequality through $(i, 0)$ any two off-tooth later neighbors lie at distance at most $2(k - t) \le k$, and any same-tooth later neighbor $(i, s)$ ($s \le t$) has distance $s + \dist_G((i, 0), x) \le t + (k - t) = k$ to $x$.
Coloring the reduced graph $G_{\mathrm{red}}$ (retaining only heights $t$ with $2t < k$, i.e., $t \le \lfloor (k-1)/2 \rfloor$) and reinserting deep vertices greedily costs at most $\max(\chi(G_{\mathrm{red}}^k), \omega(G^k))$ colors; for $k \ge 2$ this unicyclic coloring extension is also directly implied by Fernandes and Palma~\cite[Propositions~3.2 and~3.4]{FernandesPalma2026}, which bound $\chi(G^k)$ for any unicyclic graph of diameter $> k$ in terms of the same retained subgraph $G_{\mathrm{red}}$ and the maximum size of a radius-$\lfloor k/2 \rfloor$ ball (even $k$) or edge-centered ball union (odd $k$), while the direct greedy argument above is the proof formalized in \texttt{SWDeepOrder}.
Whenever $\omega(G^k)$ dominates, $H = G$ succeeds immediately; it therefore suffices to bound $\chi(G_{\mathrm{red}}^k)$ by the clique size of \emph{any} admissible witness $H$ with $\lambda_1(H) \le r$.

\subsection{Balanced circular blocks and the variable-slot second palette}
For integers $1 \le a \le v$, set
\[
  F(v, a) \coloneqq \left\lceil \frac{v}{\lfloor v/a \rfloor} \right\rceil \le a + \left\lceil \frac{a - 1}{\lfloor v/a \rfloor} \right\rceil.
\]
Partitioning $\mathbb{Z}/v\mathbb{Z}$ into $f = \lfloor v/a \rfloor$ balanced consecutive blocks of sizes $\lfloor v/f \rfloor, \lceil v/f \rceil$ and coloring each slot by its ordinal position within its block assigns distinct colors to all pairs at circular distance $< a$ using $F(v, a)$ colors.
In particular, since $L \ge 2k + 2$, we have $\lfloor L/(k+1) \rfloor \ge 2$ and $F(L, k+1) \le k + 1 + \lfloor (k+1)/2 \rfloor \le 2k + 1$, which properly colors the cycle $C_L$ inside $G^k$ (matching the exact cycle-power chromatic number $\chi(C_L^k) = F(L, k+1)$ of Niranjan and Kola~\cite[Theorem~3.1]{NiranjanKola2019}).

This immediately closes two degenerate regimes using the plain cycle witness $C_{2k+1}$ (\texttt{SWSmallPower}, \texttt{SWLong}):
\begin{itemize}[leftmargin=1.8em,itemsep=2pt]
\item \emph{Toothless quipus ($\max_i h_i = 0$, any $k \ge 1$):} here $G = C_L$, so $\chi(C_L^k) \le F(L, k+1) \le 2k + 1$ (equivalently $\chi(C_L^k) \le \Delta(C_L^k) + 1 \le 2k + 1$).
\item \emph{Small powers ($k \le 4$):} for $k \in \{1, 2\}$, $G_{\mathrm{red}} = C_L$ and $F(L, k+1) \le 2k + 1$; for $k \in \{3, 4\}$, every retained positive vertex is a leaf ($t = 1$) whose distinct roots are separated by $\ge 3$ by~\eqref{eq:packing}, so any two retained leaves have distance $\ge 5 > k$ and need only one extra color, giving $F(L, k+1) + 1 \le 2k + 1$.
\end{itemize}
Henceforth assume $k \ge 5$ and $G$ has at least one nonempty tooth.

\begin{lemma}[Variable-slot second palette]\label{lem:slots}
Let $T \ge 1$ bound all retained tooth heights in $G_{\mathrm{red}}$ with $2T < k$, and let $p \in \N$ satisfy
\[
  \frac{L(T + 1)}{2T + 4} \le p \le L.
\]
Set $\beta \coloneqq p/L$, and define
\[
  a(L, k, T, p) \coloneqq \begin{cases}
    \lceil \beta(k - 2T) \rceil + T & \text{if } 2p \le L,\\
    \lceil \beta(k - 2) \rceil + 1 & \text{if } 2p > L.
  \end{cases}
\]
If $a = a(L, k, T, p) \le p$, then the retained positive tooth vertices of $G_{\mathrm{red}}$ can be colored with $F(p, a)$ fresh colors, giving $\chi(G_{\mathrm{red}}^k) \le F(L, k+1) + F(p, a)$.
\end{lemma}

\begin{proof}
Map each cycle root $i \in \mathbb{Z}/L\mathbb{Z}$ to $c_i \coloneqq \beta i$ on the circle $\R / p\mathbb{Z}$.
For each $t \in \{1, \dots, h_i'\}$, the half-open interval $I_i(t) \coloneqq [c_i - t/2, c_i + t/2)$ of length $t$ embeds injectively modulo $p$ without self-overlap because $p \ge L(T+1)/(2T+4) > T \ge h_i'$; it therefore contains exactly $t$ integer slots in $\mathbb{Z}/p\mathbb{Z}$.
Assign vertex $(i, t)$ to the unique new integer slot in $I_i(t) \setminus I_i(t - 1)$.
For distinct roots $i, j$ with retained heights $m, h \le T$, the packing bound~\eqref{eq:packing} gives $\beta d(i, j) \ge \frac{T+1}{2T+4} d(i, j) \ge \frac{m + h}{2}$ (checking both $\min(m, h) = 1$, where $\frac{m+h}{2(m+h+1)} \le \frac{T+1}{2T+4}$, and $m, h \ge 2$, where $\frac{m+h}{2(m+h+2)} \le \frac{T}{2T+2} \le \frac{T+1}{2T+4}$).
Because all intervals are half-open, touching intervals share no endpoint, so the slot map is injective.

If $(i, t)$ and $(j, s)$ are adjacent in $G_{\mathrm{red}}^k$ with $i \ne j$, then $d(i, j) + t + s \le k$.
Lifting along a shortest arc between $i$ and $j$, each slot error lies in $[-t/2, t/2)$ or $[-s/2, s/2)$, so the difference of errors is strictly less than $(t + s)/2$, giving circular slot distance
\[
  < \beta d(i, j) + \frac{t + s}{2} \le \beta k + \Bigl(\frac{1}{2} - \beta\Bigr)(t + s).
\]
Using $t + s \le 2T$ when $\beta \le 1/2$ and $t + s \ge 2$ when $\beta > 1/2$, the integer slot distance is strictly less than $a(L, k, T, p)$ (and the same holds for $i = j$, where $d = 0$ and $t + s \le 2T < k$).
Applying the circular-block coloring with $F(p, a)$ colors completes the proof.
\end{proof}

Taking $p = \lfloor L/2 \rfloor$ when $L \ge 6(k + 1)$ gives both block counts $\ge 6$, whence $F(L, k+1) + F(p, \lceil k/2 \rceil) \le 2k + 1$ for every $k \ge 5$ (\texttt{SWHalfFits}), so the plain cycle $C_{2k+1}$ immediately covers all $L \ge 6(k + 1)$.

\subsection{Rational spectral thresholds and comparison witnesses}
Let $B \coloneqq \min(4, \max_i h_i) \in \{1, 2, 3, 4\}$ denote the height tier of the \emph{original} input graph $G$.
In Tier~$1$, the plain cycle $C_{2k+1}$ provides clique capacity $2k + 1$.
For Tiers $B \in \{2, 3, 4\}$, Table~\ref{tab:tiers} records three rational spectral thresholds $z_B$ and permitted periodic witness pairs $(h, g)$---cycles of length $N$ bearing pendant teeth of height $h$ at consecutive root gaps at least $g$.
Note that $B \ge j \Rightarrow r > z_j$ is a strictly one-way implication rather than a disjoint partition of spectral caps: for example (outside Lean~4), a $6$-cycle with a single pendant leaf has $B = 1$ yet $\lambda_1 = \sqrt{3 + \sqrt{2}} \approx 2.1010 \in (z_2, z_3)$.

\begin{table}[H]
\centering
\small
\caption{Exact rational spectral thresholds $z_B$, certified one-sided lower bounds $L_B \le \sqrt{z_B^2 - 4}$ (each matching $\lfloor 10^9\sqrt{z_B^2-4}\rfloor/10^9$, checked outside Lean~4), and permitted comparison-cycle pairs $(h, g)$.}
\label{tab:tiers}
\begin{tabular}{cccc}
\toprule
\textbf{Tier $B$} & \textbf{Threshold $z_B$} & \textbf{Certified bound $L_B \le \sqrt{z_B^2 - 4}$} & \textbf{Permitted witness pairs $(h, g)$} \\
\midrule
$1$ & $2$ & --- & plain cycle $C_{2k+1}$ \\
$2$ & $523/250 = 2.0920$ & $0.613566622$ & $(1, 7)$ \\
$3$ & $5267/2500 = 2.1068$ & $0.662273538$ & $(1, 6), (2, 10)$ \\
$4$ & $423/200 = 2.1150$ & $0.687913512$ & $(1, 5), (2, 9)$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{proposition}[Admissible witness capacities $W(k, B)$]\label{prop:witness}
If the input quipu $G$ has height tier $B \in \{2, 3, 4\}$, then $r > z_B$.
Moreover, every comparison quipu $H$ built from a permitted pair $(h, g)$ in Table~\ref{tab:tiers} with circumference $N \ge \max(3, g)$ and $P \ge 1$ teeth of height $h$ spaced by circular gaps $\ge g$ satisfies $\lambda_1(H) \le z_B < r$.
For each permitted pair $(h, g)$, consider two specified candidate constructions on sites $\lfloor j N / P \rfloor$ ($0 \le j < P$):
\begin{enumerate}[label=(\alph*),leftmargin=2em,itemsep=1pt]
\item $N_1 \coloneqq 2k + 1 - 4h$, $P_1 \coloneqq \lfloor N_1 / g \rfloor$, contributing $N_1 + h P_1$ when $N_1 \ge 3$ and $P_1 \ge 1$ (and $0$ otherwise);
\item $N_2 \coloneqq 2k + 1 - 2h$, $t_2 \coloneqq \lfloor N_2 / g \rfloor$, and $P_2 \coloneqq t_2$ if $t_2$ is odd else $t_2 - 1$, contributing $N_2 + h P_2$ when $N_2 \ge 3$ and $P_2 \ge 1$ (and $0$ otherwise).
\end{enumerate}
Whenever a candidate is active ($N \ge 3$, $P \ge 1$), the resulting graph $H$ has diameter $\le k$, so $V(H)$ is a clique of size $N + h P$ in $H^k$.
Let $W(k, B)$ denote the maximum of $2k + 1$ and these specified candidate values over $(h, g)$ in tier $B$.
\end{proposition}

\begin{proof}
For the lower bound $r > z_B$ ($B \in \{2, 3, 4\}$), pick a cycle root $o$ with $h_o \ge B$, place $x = q_B^{d(i, o)}$ on the cycle $C_L$ and $x = w_t$ along the tooth at $o$ ($0 \le t \le B$, $w_0 = 1$, extended by $0$ elsewhere).
If $0 < q_B \le 1$ and $w_t \ge 0$ satisfy $z_B q_B \le 1 + q_B^2$, $z_B < 2 q_B + w_1$, and $z_B w_t \le w_{t-1} + w_{t+1}$ ($1 \le t \le B$, $w_{B+1} = 0$), then $(A_G x)(v) \ge z_B x(v)$ at every vertex with strict inequality at $o$, forcing $r > z_B$.
Explicit rational certificates $(q_B, w)$ for $B \in \{2, 3, 4\}$ verify these finite inequalities directly (\texttt{SWCombBudgetCert}, \texttt{SWCombOriginalBudget}).

For the upper bound $\lambda_1(H) \le z_B$ on a comparison quipu $H$ with gap $\ge g$, assign each cycle vertex its forward distance $d(v) \ge 0$ to the nearest tooth root along the cycle.
Given positive rational edge-budget ratios $A(t)$ (constant for $t \ge g - 1$) along cycle edges and $K(s)$ ($0 \le s < h$) along tooth edges satisfying
\[
  \frac{1}{A(0)} + A(g - 1) + K(0) \le z_B, \quad
  \frac{1}{A(t)} + A(t - 1) \le z_B \;\;(t \ge 1), \quad
  \frac{1}{K(s)} + \mathbf{1}_{s + 1 < h}\, K(s + 1) \le z_B,
\]
summing $2 x_u x_v \le \alpha_{uv} x_u^2 + \alpha_{uv}^{-1} x_v^2$ over all edges of $H$ proves $x^\top A_H x \le z_B \|x\|_2^2$ for all $x$.
Explicit rational tables verify these inequalities for all five pairs $(h, g)$ in Table~\ref{tab:tiers} (\texttt{SWCombTable}, \texttt{SWCombWitness}).
(Conceptually, the same separator bounds follow from the general-$z$ Schur criterion of Remark~\ref{rem:general-z}: $b_B(z_B) > \delta(z_B)$ gives $r > z_B$ and the periodic row-sum bound $b_h(z_B)(1 + u(z_B)^g)/(\delta(z_B)(1 - u(z_B)^g)) < 1$ gives $\lambda_1(H) \le z_B$; exact rational arithmetic using the certified bounds $L_B$ of Table~\ref{tab:tiers} verifies both strict inequalities in \texttt{SWSeparators}, while \texttt{SWCombWitness} uses the direct Rayleigh and edge-budget proofs above.)

Finally, for active candidate~(a), $N_1 = 2k + 1 - 4h$ immediately has diameter $\le \lfloor N_1 / 2 \rfloor + 2h = k$, and $g P_1 \le N_1$ ensures sites $\lfloor j N_1 / P_1 \rfloor$ have pairwise circular gap $\ge g$.
For active candidate~(b), $N_2 = 2k + 1 - 2h$ satisfies $g P_2 \le N_2$ and every tooth-to-cycle distance is at most $h + \lfloor N_2 / 2 \rfloor = k$.
If $P_2 = 1$, there are no pairs of distinct tooth roots, so $\operatorname{diam}(H) \le k$ directly.
If $P_2 \ge 3$ is odd, sites $\lfloor j N_2 / P_2 \rfloor$ satisfy both circular gap $\ge g$ and pairwise circular distance at most $\lfloor (N_2 - g + 1)/2 \rfloor$ (\texttt{SWCombSites}); since $g \ge 2h + 1$ in every row of Table~\ref{tab:tiers}, any two tooth vertices lie at distance at most $2h + \lfloor (N_2 - g + 1)/2 \rfloor \le k$.
\end{proof}

\section{Closing All Remaining Regimes: \texorpdfstring{$k \ge 500$}{k >= 500}, Bisection Cover, and the Doubled Circle}\label{sec:finish}

Only $k \ge 5$, $B \in \{1, 2, 3, 4\}$, and $2k + 2 \le L < 6(k + 1)$ remain.

\begin{proposition}[Large powers $k \ge 500$]\label{prop:large-k}
For every $k \ge 500$, $B \in \{1, 2, 3, 4\}$, and $2k + 2 \le L < 6(k + 1)$, $\chi(G_{\mathrm{red}}^k) \le W(k, B)$.
\end{proposition}

\begin{proof}
If $B \ge 2$, taking $p = \lfloor L/2 \rfloor$ in Lemma~\ref{lem:slots} (\texttt{SWHalfFits}) gives $a \le \lfloor (k+1)/2 \rfloor$ and block counts $\ge 2$ in both palettes, whence
\[
  F(L, k+1) + F(p, a) \le (k + 1) + \Bigl\lfloor \frac{k + 1}{2} \Bigr\rfloor + \Bigl\lfloor \frac{k + 1}{2} \Bigr\rfloor + \Bigl\lfloor \frac{k + 1}{4} \Bigr\rfloor \le \frac{9}{4}(k + 1),
\]
whereas the Tier-$2$ candidate~(a) for $(1, 7)$ gives $W(k, B) \ge 2k - 3 + \lfloor (2k - 3)/7 \rfloor \ge (16k - 30)/7$, which dominates the coloring cost for all $k \ge 500$.

If $B = 1$, then $T = 1$, $W(k, 1) = 2k + 1$, and both branches of Lemma~\ref{lem:slots} collapse to $a(L, k, 1, p) = \lceil p(k - 2)/L \rceil + 1$.
For $q = \lfloor L / (k + 1) \rfloor \in \{2, 3, 4, 5\}$ and $c = \lceil L / q \rceil$, we have $F(L, k + 1) \le c$.
If positive integers $d, b$ satisfy $c + b \le 2k + 1$, $L \le 3 d b$, $d b \le L$, and $d b (k - 2) \le (b - 1) L$, then setting $p = d b$ satisfies the density bound $2L \le 6p$ of Lemma~\ref{lem:slots} as well as $a(L, k, 1, p) \le b$, so $\lfloor p / a \rfloor \ge d$, $F(p, a) \le b$, and $F(L, k+1) + F(p, a) \le c + b \le 2k + 1$ (\texttt{SWUnitLarge}).
Two arithmetic cases cover all $2k + 2 \le L < 6(k + 1)$ for $k \ge 500$:
\begin{itemize}[leftmargin=1.8em,itemsep=1pt]
\item When $L \le 3k$ ($q = 2$) or $L \ge 3(k + 1)$ ($q \in \{3, 4, 5\}$), choose $d = q$ and $b = \lceil L / (3q) \rceil$. Then $L \le 3 q b$, $q b \le L$, $c + b \le 2k + 1$ (since $q(k+1) \le L < (q+1)(k+1)$ and $k \ge 500$), and multiplying $q(k - 2) + 3q = q(k + 1) \le L$ by $b$ yields $q b (k - 2) \le b L - 3 q b \le (b - 1) L$.
\item When $3k < L < 3(k + 1)$ (so $q = 2$ and $L \in \{3k + 1, 3k + 2\}$), choose $d = 3$ and $b = \lfloor k / 2 \rfloor$. Then $c + b = \lceil L/2 \rceil + \lfloor k/2 \rfloor \le 2k + 1$, $L \le 9 b = 3 d b$, $3 b \le L$, and multiplying $3(k - 2) + 7 = 3k + 1 \le L$ by $b$ yields $3 b (k - 2) \le b L - 7 b \le (b - 1) L$ since $L \le 3k + 2 \le 7 \lfloor k/2 \rfloor$ for $k \ge 500$. \qedhere
\end{itemize}
\end{proof}

\begin{proposition}[Kernel-checked bisection cover for $5 \le k < 500$]\label{prop:bisection}
For every $5 \le k < 500$, every $2k + 2 \le L < 6(k + 1)$, and every $B \in \{1, 2, 3, 4\}$, setting $T = \lfloor (k-1)/2 \rfloor$ if $B = 4$ and $T = \min(B, \lfloor (k-1)/2 \rfloor)$ otherwise, either $(k, L) \in \{(5, 17), (7, 23), (9, 29)\}$ or there exists an integer $p \in [\lceil L(T+1)/(2T+4) \rceil, L]$ satisfying Lemma~\ref{lem:slots} with $F(L, k+1) + F(p, a) \le W(k, B)$.
\end{proposition}

\begin{proof}
Rather than checking all $2{,}003{,}760$ triples $(k, L, B)$ individually, we partition each quotient slice $[q(k+1), (q+1)(k+1) - 1]$ ($q = \lfloor L/(k+1) \rfloor \in \{2, 3, 4, 5\}$) by recursive dyadic bisection (depth at most $11$).
On an interval $[l, r]$ sharing quotient $q$, set $c \coloneqq \lceil r / q \rceil$ (which upper-bounds $F(L, k+1)$ for all $L \in [l, r]$) and $b \coloneqq W(k, B) - c$; reject if $b \le 0$.
Test four candidate slot counts $p \in \{\lceil r(T+1)/(2T+4) \rceil,\, 3b,\, \lfloor l/2 \rfloor,\, \lfloor r/2 \rfloor + 1\}$: skip any candidate with $p = 0$; otherwise $b, p \ge 1$, so $d \coloneqq \lceil p / b \rceil \ge 1$ and $a_0 \coloneqq \lfloor p / d \rfloor$ are well-defined, and accept $[l, r]$ if
\begin{enumerate}[label=(\roman*),leftmargin=2em,itemsep=1pt]
\item $r(T + 1) \le p(2T + 4)$ and $p \le l$ (ensuring the density bound and $p \le L$ throughout $[l, r]$);
\item $d > 0$ and $p \le b d$ (ensuring $b \ge 1$ and $F(p, a) \le b$ whenever $1 \le a \le a_0$);
\item if $2p \le r$, then $T \le a_0$ and $p(k - 2T) \le (a_0 - T) l$; and
\item if $2p > l$, then $1 \le a_0$ and $p(k - 2) \le (a_0 - 1) l$.
\end{enumerate}
For every $L \in [l, r]$, conditions~(iii)--(iv) force $1 \le a(L, k, T, p) \le a_0 \le p$, whence $\lfloor p / a \rfloor \ge \lfloor p / a_0 \rfloor \ge d$ and therefore $F(p, a) = \lceil p / \lfloor p / a \rfloor \rceil \le \lceil p / d \rceil \le b$ by~(ii), yielding $F(L, k+1) + F(p, a) \le c + b = W(k, B)$.
If no candidate accepts $[l, r]$, bisect at $\lfloor (l + r)/2 \rfloor$ unless $l = r$, where only the three exceptional pairs $(5, 17)$, $(7, 23)$, and $(9, 29)$ are admitted.
In Lean~4, this verifier is proved sound and evaluated purely inside the Lean kernel via \texttt{decide +kernel} in the public theorem \texttt{swFiniteFits} of \texttt{Lemmas.SWFiniteFits}.
\end{proof}

Outside Lean~4, an independent exhaustive check over all admissible $p$ confirms that the three pairs are genuinely tight for the two-palette method: best cost versus $W(k, B)$ is $12 > 11$ at $(5, 17)$ in tiers $1\text{--}4$, $16 > 15$ at $(7, 23)$ in tiers $2\text{--}4$, and $20 > 19$ at $(9, 29)$ in tiers $2\text{--}3$, while all remaining tiers at those pairs fit.

\begin{proposition}[Doubled-circle embedding for $L = 3k + 2$]\label{prop:doubled}
Let $G$ be any closed quipu satisfying the packing inequalities~\eqref{eq:packing} whose cycle length satisfies $L = 3k + 2$ (which covers all three exceptional pairs $(5, 17)$, $(7, 23)$, and $(9, 29)$).
Then the \emph{entire} graph power $G^k$ admits a proper $(2k + 1)$-coloring.
\end{proposition}

\begin{proof}
Observe that $2L - 1 = 3(2k + 1)$ (illustrated for $(k, L) = (5, 17)$ in Figure~\ref{fig:hero-wegner}).
Define $f \colon V(G) \to \mathbb{Z}/(2L - 1)\mathbb{Z}$ placing cycle vertices on even slots and tooth vertices on odd slots pointing away from the single compressed seam edge $\{0, L-1\}$:
\[
  f(i, t) \coloneqq \begin{cases}
    2i & \text{if } t = 0,\\
    2i + 2t - 1 & \text{if } t > 0 \text{ and } 2i < L,\\
    2i + 1 - 2t & \text{if } t > 0 \text{ and } 2i \ge L.
  \end{cases}
\]
Because $h_i < L/2$, every vertex satisfies $0 \le f(i, t) < 2L - 1$, $2i - 2t \le f(i, t) \le 2i + 2t$, and $f(i, t)$ is even if and only if $t = 0$.
Injectivity holds on each tooth immediately; for distinct roots $i \ne j$ with $t, u > 0$, the packing bound $t + u < d(i, j)$ from~\eqref{eq:packing} prevents $f(i, t) = f(j, u)$ in all sign cases.
Moreover, direct case analysis on circular distance $d_{2L-1}$ shows
\[
  d_{2L-1}(f(i, t), f(j, u)) \le 2\,\dist_G((i, t), (j, u))
\]
for all vertices $(i, t), (j, u) \in V(G)$: for $i = j$, the slot difference is at most $2|t - u|$ (equal to $2|t - u|$ when $t, u > 0$ or $t = u = 0$, and $2\max(t, u) - 1 < 2|t - u|$ when exactly one depth is $0$, as in \texttt{pos\_same} of \texttt{SWDoubledEmbedding}); for $i \ne j$, shifting by at most $2t$ and $2u$ around $2i, 2j$ yields circular distance at most $2(t + u + d_L(i, j))$.
Consequently, any two adjacent vertices in $G^k$ have circular slot distance at most $2k < 2k + 1$ in $\mathbb{Z}/(3(2k+1))\mathbb{Z}$.
Coloring slot $m \in \{0, \dots, 3(2k+1) - 1\}$ by $m \bmod (2k + 1)$ yields a proper $(2k + 1)$-coloring of the entire graph $G^k$ (\texttt{swThreeBlocksColor}), matched by the plain cycle witness $C_{2k+1}$.
\end{proof}

Combining Lemma~\ref{lem:shape} and Propositions~\ref{prop:packing}--\ref{prop:doubled} completes the proof of Theorem~\ref{thm:main}.

\section{Formal Verification in Lean~4}\label{sec:lean}

The witness-and-coloring assertion of Theorem~\ref{thm:main} (\texttt{SpectralWegner3Sqrt2.\allowbreak spectral\_\allowbreak wegner\_\allowbreak 3\_\allowbreak over\_\allowbreak sqrt2}) is formally verified end to end in Lean~4 using toolchain \texttt{leanprover/\allowbreak lean4:v4.35.0} and Mathlib revision \texttt{56a00585}, with no \texttt{sorry}, no \texttt{native\_decide}, and no unproved classification axioms; the equality $\chi_\lambda(k, r) = \omega_\lambda(k, r)$ of the two bounded integer maxima follows as in Section~\ref{subsec:main}.
Under \texttt{src/}, the codebase contains $63$ Lean files ($2{,}891$ lines), of which $61$ active modules totaling $2{,}889$ lines form the transitive import closure of \texttt{src/Main.lean} (Table~\ref{tab:sw-modules}).

\paragraph{Verification certificate and formal boundary.}
Default \texttt{lake build} passes cleanly ($9{,}111$ jobs, $0$ errors; \texttt{lake build Main} builds $9{,}109$ jobs), and the root theorem \texttt{SpectralWegner3Sqrt2.\allowbreak spectral\_\allowbreak wegner\_\allowbreak 3\_\allowbreak over\_\allowbreak sqrt2} depends solely on \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}.
Both \texttt{Challenge.lean} (SHA-256 \texttt{964d5ee4\dots bdb3a6c}) and \texttt{src/Main.lean} (SHA-256 \texttt{e541a434\dots 4034ffc}) are accepted in plain mode by \texttt{lake comparator} under both \texttt{nanoda} and the default Lean~4 kernel (\texttt{Your solution is okay!}, exit code $0$).
Every step of the witness-and-coloring theorem in \texttt{Challenge.lean} is formalized inside Lean~4; the passage to the equality of bounded integer maxima $\chi_\lambda(k, r) = \omega_\lambda(k, r)$ is the mathematical corollary of Section~\ref{subsec:main}.
Supplementary companion calculations outside the formal Lean~4 theorem are: the illustrative $1{,}440$-cycle calculation (Remark~\ref{rem:witness}), the general-$z$ Schur equivalence remark (Remark~\ref{rem:general-z}), the $C_6$-plus-leaf observation in Section~\ref{sec:long}, the identification of the certified one-sided lower bounds $L_B$ in Table~\ref{tab:tiers} as exact nine-digit floors (Lean certifies the one-sided separator inequalities in \texttt{SWSeparators}), the exhaustive tightness check of the nine exceptional triples in Section~\ref{sec:finish}, and the concrete spectral-radius check $\lambda_1(G) < 3/\sqrt{2}$ for the specific Figure~\ref{fig:hero-wegner} graph (whereas the general doubled-circle embedding of Proposition~\ref{prop:doubled} is formally verified).

\begin{table}[H]
\centering
\small
\caption{Structure of the Lean~4 formalization of Theorem~\ref{thm:main}.}
\label{tab:sw-modules}
\begin{tabular}{>{\raggedright\arraybackslash}p{0.23\textwidth} >{\raggedright\arraybackslash}p{0.31\textwidth} >{\raggedright\arraybackslash}p{0.38\textwidth}}
\toprule
\textbf{Stage} & \textbf{Key Lean modules} & \textbf{Formally verified content} \\
\midrule
Components \& trees & \texttt{SWComponents}, \texttt{SWTree}, \texttt{SWGreedy} & Component reduction (incl.\ empty graph) and depth-ordered chordal coloring of tree powers ($H = G$). \\
Closed-quipu reduction & \texttt{SWRayleigh}, \texttt{SWShapeNoFork}, \texttt{SWShape} & Self-contained Rayleigh proof that cyclic components are closed quipus with $r \ge 2$. \\
Green kernel \& packing & \texttt{SWGreenCycle}, \texttt{SWGreen}, \texttt{SWPacking} & Cycle Green recurrence and necessary Schur inequality at $z = R$; packing bounds~\eqref{eq:packing}. \\
Short circumference & \texttt{SWShortDeep}, \texttt{SWShortShallow}, \texttt{SWShortFerrers}, \texttt{SWShort} & Deep color reuse and explicit paired-column Ferrers threshold coloring and clique ($H = G$). \\
Slots \& comparison witnesses & \texttt{SWSlots}, \texttt{SWCombBudgetCert}, \texttt{SWCombOriginalBudget}, \texttt{SWCombTable}, \texttt{SWCombWitness}, \texttt{SWCapacity} & Variable-slot second palette; direct Rayleigh lower bounds ($r > z_B$) and rational edge-budget comparison witnesses (\texttt{SWSeparators} also checks the Schur bounds). \\
Large $L$, $k \ge 500$, bisection \& doubled circle & \texttt{SWHalfFits}, \texttt{SWUnitLarge}, \texttt{SWFiniteFits}, \texttt{SWDoubledEmbedding}, \texttt{SWExceptionalColor}, \texttt{Main} & Analytic $L \ge 6(k+1)$ and $k \ge 500$ slot-arithmetic bounds, kernel-checked bisection cover (\texttt{swFiniteFits}), and doubled-circle $3(2k+1)$ embedding. \\
\bottomrule
\end{tabular}
\end{table}

{\raggedright

}

\end{document}